\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=28mm,top=27mm,bottom=26mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,newtxtext,newtxmath,microtype,booktabs}
\usepackage{xcolor}
\definecolor{link}{HTML}{124E6B}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksdepth=3,
  pdfauthor={Chung Pang Mok and Satyabrat Sahoo},
  pdftitle={The generalized Fermat equations of signatures (r,r,p) and (p,p,r) over cyclotomic fields}]{hyperref}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\rr}{\mathfrak r}
\newcommand{\LL}{\mathfrak l}
\newcommand{\N}{\mathrm N}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\eps}{\varepsilon}
\newcommand{\mass}{\mathcal C}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ii}{\mathrm i}
\newcommand{\rrpsign}{\ensuremath{(r,r,p)}}
\newcommand{\pprsign}{\ensuremath{(p,p,r)}}
\newcommand{\K}{\Q(\zeta_r)}
\begin{document}
\title{\large The generalized Fermat equations of signatures\\
\texorpdfstring{\rrpsign\ and \pprsign}{(r,r,p) and (p,p,r)} over cyclotomic fields}
\author{Chung Pang Mok}
\address[Chung Pang Mok]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China}
\email{cpmok@simis.cn}
\author{Satyabrat Sahoo}
\address[Satyabrat Sahoo]{Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai 200433, China}
\email{sahoos@simis.cn}
\thanks{Satyabrat Sahoo is the corresponding author.}
\dedicatory{\upshape December 30, 2026}

\begin{abstract}
For each prime \(r\ge5\), we prove that the generalized Fermat
equation of signature \((r,r,p)\), namely \(x^r+y^r=z^p\), has no nontrivial primitive solutions in \(\mathbb{Z}[\zeta_r]\) for every prime \(p\ge\min\{20r,1000\}\). 
For each prime \(r\), we also prove that the generalized Fermat
equation of signature \((p,p,r)\), namely  \(x^p+y^p=z^r\), has no nontrivial primitive solutions in
\(\mathbb{Z}[\zeta_r]\) when \(x/y\) is not a root of unity, for every prime \(p\ge200+125\log r\). We also explicitly
determine all nontrivial primitive solutions for which \(x/y\) is
a root of unity.
Our proofs rely on height inequalities for nontrivial primitive
solutions of these equations, which we derive from the spectral
inequality in OpenAI's Lean proof of Beal's conjecture.
\end{abstract}
\vspace*{-10pt}
\maketitle
\thispagestyle{plain}
\vspace{-14pt}

\section{Introduction}\label{sec:intro}

Since Wiles's proof of Fermat's Last Theorem~\cite{TW,Wiles},
considerable progress has been made in the study of the generalized
Fermat equation
\begin{equation}\label{eq:gfe}
                     Ax^p+By^q+Cz^r=0,
\end{equation}
where \(A,B,C\) are nonzero integers with \(\gcd(A,B,C)=1\) and
\(p,q,r\ge2\) are integers satisfying
$
                     \frac1p+\frac1q+\frac1r<1.
$
The triple \((p,q,r)\) is called the \emph{signature} of
\eqref{eq:gfe}. An integer solution \((x,y,z)\) is \emph{nontrivial}
if \(xyz\ne0\) and \emph{primitive} if \(\gcd(x,y,z)=1\).

The following finiteness statement for triples of bases is related
to the Fermat--Catalan conjecture of Darmon and Granville~\cite{DG}.

\begin{conjecture}\label{conj:gfe}
Fix nonzero integers \(A,B,C\) with \(\gcd(A,B,C)=1\). As the
integers \(p,q,r\ge2\) vary subject to \(1/p+1/q+1/r<1\), only
finitely many nontrivial primitive triples \((x,y,z)\in\Z^3\)
satisfy \eqref{eq:gfe}.
\end{conjecture}
Darmon and Granville proved
Conjecture~\ref{conj:gfe} for each fixed signature.

\begin{theorem}[{\cite[Theorem~2]{DG}}]\label{thm:DG}
Let \(A,B,C\) be fixed nonzero integers and let \(p,q,r\ge2\)
be fixed integers with \(1/p+1/q+1/r<1\). Then \eqref{eq:gfe}
has only finitely many nontrivial primitive integer solutions.
\end{theorem}

For varying signatures, Sernau~\cite{Sernau} has given a Lean proof
of the finiteness of the triples \((x^p,y^q,z^r)\) satisfying
\(Ax^p+By^q=Cz^r\) for fixed positive coefficients and coprime
positive integers \(x,y,z\), subject to \(1/p+1/q+1/r<1\).
See Sutherland~\cite{Sutherland} for the verification. 
We consider two families of signatures in which two exponents
are equal, namely \((r,r,p)\) and \((p,p,r)\). In both families we fix a prime \(r\) and let \(p\)
vary over the primes.

\subsection{Earlier work on the signature \texorpdfstring{\((r,r,p)\)}{(r,r,p)}}
For \(r=5\), Billerey, Chen, Dieulefait and Freitas~\cite[Theorems~3 and~4]{MultiFrey}
proved that \(x^5+y^5=z^p\) has no nontrivial primitive integer
solution for which at least one of \(2,5,p\) divides \(z\).
For \(r=7\)~\cite{DarmonII} and \(r=11\)~\cite{DarmonI}, the same authors
excluded nontrivial primitive integer solutions of \(x^r+y^r=z^n\)
for every integer \(n\ge2\) when \(2\mid x+y\) or \(r\mid x+y\).

Let \(r\ge5\) be a fixed prime and put
\(F_r=\Q(\zeta_r+\zeta_r^{-1})\). Let \(F\) be a totally real number
field and put \(E=F(\zeta_r+\zeta_r^{-1})\).
Mocanu~\cite[Theorem~4]{Moc} gave an \(S\)-unit criterion
over \(E\) which, for all sufficiently large primes \(p\),
excludes nontrivial primitive solutions of \(x^r+y^r=z^p\) in
\(\OO_E\) with \(\mathfrak P\mid z\), where
\(\mathfrak P\) is the prime above \(2\) in the criterion.
For odd \(d\in\OO_F\setminus\{0\}\), Jha and
Sahoo~\cite[Theorem~2.2 and Corollary~2.4]{JS} gave an \(S\)-unit
criterion excluding nontrivial primitive solutions of \(x^r+y^r=dz^p\)
in \(\OO_F\) with \(2\mid z\) for all sufficiently large primes \(p\).
For \(r=5\) and even \(d\), they also considered solutions with
\(z\ne\pm1\) and \(\mathfrak P\nmid z\) for every prime
\(\mathfrak P\) of \(F\) above \(2\).

Over \(\Z\), Kara, Mocanu and \"Ozman~\cite{KMO} considered
\(x^r+y^r=Dz^p\) for \(D\ne0\) with \(r\nmid D\). Assuming the
weak Frey--Mazur conjecture and, when \(r\equiv1\pmod4\), the
Eichler--Shimura conjecture over \(F_r\), they excluded nontrivial
primitive solutions with \(|z|>1\) for all sufficiently large primes
\(p\) depending on \(r\) and \(D\). For each prime \(r\ge11\),
Freitas~\cite[Theorem~1.1]{Freitas} proved unconditionally that for
infinitely many integers \(D>2\) the equation has no integer solutions
with \(xyz\ne0\) and \(\gcd(x,y)=1\) for all sufficiently large
primes \(p\) depending on \(r\) and \(D\).

Two recent results concern integer solutions when \(D=1\).
In each result \(p\) is a sufficiently large prime, with a bound
depending on \(r\). Freitas and Mocanu~\cite[Theorem~1.4 and
Corollary~1.5]{FM} verified a criterion excluding nontrivial primitive
solutions with \(2\mid z\) for \(3160\) primes \(5\le r\le100000\).
For the \(250\) primes \(5\le r<3000\) for which \(2\) is inert
in \(F_r\), Billerey, Chen, Dieulefait and Freitas~\cite[Theorem~1.4]{Legendre}
used Legendre descent to exclude nontrivial primitive solutions with
\(2\nmid z\) and \(r\mid z\). Here \(r\mid z\) is equivalent to
\(r\mid x+y\), since \(z^p\equiv x+y\pmod r\).
For the \(143\) primes common to the two sets, the combined result
excludes all nontrivial primitive integer solutions with \(r\mid z\),
regardless of the parity of \(z\)~\cite[Corollary~1.5]{Legendre}.

\subsection{Earlier work on the signature \texorpdfstring{\((p,p,r)\)}{(p,p,r)}}
Darmon and Merel~\cite[Main Theorem, parts~(2) and~(3)]{DM}
proved that \(x^n+y^n=z^2\) has no nontrivial primitive integer
solutions for any integer \(n\ge4\). For \(x^n+y^n=z^3\) they
obtained the same conclusion for every integer \(n\ge3\), assuming
the modularity of all elliptic curves over \(\Q\). The modularity
theorem of Breuil, Conrad, Diamond and Taylor~\cite[Theorem~A]{BCDT}
makes the latter result unconditional.

For a fixed regular prime \(r\ge5\), Billerey, Chen, Dieulefait
and Freitas~\cite[Theorem~1]{BCDF} proved that, for all sufficiently
large primes \(p\), the equation \(x^p+y^p=z^r\) has no nontrivial
primitive integer solutions with \(r\mid xy\) and \(2\nmid xy\). For \(r=5\),
Chen and Koutsianas~\cite[Theorem~1.1]{CK} excluded nontrivial
primitive integer solutions of \(x^n+y^n=z^5\) for every integer
\(n\ge3\) when exactly one of \(2\) and \(5\) divides \(xy\).

\subsection{Limitations of the modular method}
For the signature \rrpsign, one difficulty is to eliminate the
Hilbert newforms that arise after level lowering. In the approach
of Billerey, Chen, Dieulefait and Freitas~\cite[\S1]{Legendre}, these
are forms over \(F_r\), a field of degree \((r-1)/2\) over \(\Q\).
Computing the relevant spaces of Hilbert newforms becomes impractical
as \(r\) grows. For odd \(z\) with \(r\mid z\), the authors avoid
this computation by Legendre descent. Starting from a congruence
modulo \(p\), they study the representation of a candidate newform
modulo a prime above \(r\).

For the signature \pprsign\ with \(r\ge5\), Darmon's approach uses
higher-dimensional Frey abelian varieties~\cite{BCDF,CK}.
Already for \(r=5\), Chen and Koutsianas~\cite[Theorem~1.2 and \S10]{CK}
identify two difficulties in their argument for large primes \(p\).
When \(10\mid xy\), one must prove that the residual representation
attached to the Frey variety is irreducible. When \(\gcd(xy,10)=1\),
one must rule out congruences with forms having complex multiplication
arising from the trivial solutions \((a,-a,0)\).

Over \(\Z\), for \(p,r\ge3\), the Lean proof of Beal's conjecture
by OpenAI~\cite{Lean} rules out nontrivial primitive solutions for
both signatures. Indeed, grouping the three terms according to sign
and taking absolute values gives an equation in positive integers.
This argument does not extend to arbitrary cyclotomic integers.
For odd \(r\), the full cyclotomic field is totally imaginary, so
the Hilbert modularity results used over \(F_r\) do not apply
directly to a Frey variety defined only over \(\Q(\zeta_r)\).

\subsection{Main results}\label{sec:mainresults}
Let \(r\) be a prime, let \(\zeta=\zeta_r\) be a primitive \(r\)-th
root of unity and put \(K=\K\). In this paper we study the equations
\begin{align}
                       x^r+y^r&=z^p,\label{eq:fermat}\\
                       x^p+y^p&=z^r\label{eq:main}
\end{align}
over the full cyclotomic field \(K\). We call a solution
\((x,y,z)\in\OO_K^3\) \emph{nontrivial} if \(xyz\ne0\), and
\emph{primitive} if \(x\OO_K+y\OO_K+z\OO_K=\OO_K\). Here
\(\OO_K=\Z[\zeta]\). We denote the group of roots of unity in \(K\)
by \(\mu(K)\). All logarithms are natural. We impose no regularity
condition on \(r\) or local conditions on the variables. When
\(p=r\ge5\), the two equations coincide, and Mok and
Zheng~\cite[Theorem~1]{MZ} have proved that there are no
nontrivial solutions in \(K\).

For odd \(r\), the form \(X^r+Y^r\) in \eqref{eq:fermat} splits over
\(K\). For distinct odd primes \(p,r\), the form \(X^p+Y^p\) in
\eqref{eq:main} does not. The distinction is already apparent when
\(x/y\) is a root of unity. For \(r\ge5\) this is impossible in a
nontrivial primitive solution of \eqref{eq:fermat}, whereas it gives
a family of solutions of \eqref{eq:main} for distinct odd primes
\(p,r\).
We now state the main results of this article.
\begin{theorem}\label{thm:rrp}
Let \(r\ge5\) be a prime and put \(K=\K\). For every prime
\(p\ge\min\{20r,1000\}\), the equation
\[
                        x^r+y^r=z^p
\]
has no nontrivial primitive solution in \(\OO_K\). Moreover, for
every prime \(p\) there is no nontrivial primitive solution with
\(z\in\OO_K^\times\).
\end{theorem}

\begin{theorem}\label{thm:ppr}
Let \(r\) be a prime and put \(K=\K\). For every prime
\begin{equation}\label{eq:range}
                         p\ge200+125\log r ,
\end{equation}
the equation \(x^p+y^p=z^r\) has no nontrivial primitive solution
in \(\OO_K\) with \(x/y\notin\mu(K)\).
\end{theorem}

\begin{corollary}\label{cor:all}
Let \(p,r\) be primes satisfying \eqref{eq:range}. If \(r=2\) or
\(p=r\), then \eqref{eq:main} has no nontrivial primitive solution
in \(\OO_K\). Otherwise, fix \(a,b\in\Z\) with \(rb-pa=1\) and put
\(U_j=1+\zeta^{jp}\) for \(1\le j<r\). All nontrivial primitive
solutions of \eqref{eq:main} are given by
\begin{equation}\label{eq:family}
 (x,y,z)=(\zeta^j U_j^a w^r,\ U_j^a w^r,\ U_j^b w^p),
 \qquad 1\le j<r,\quad w\in\OO_K^\times .
\end{equation}
In particular, all three coordinates are units.
\end{corollary}

\begin{samepage}
\begin{corollary}\label{cor:uniform}
Let \(p\ge1000\) be a prime. For every prime \(r\ge5\),
\eqref{eq:fermat} has no nontrivial primitive solution in \(\OO_K\).
For every prime \(r\le601\), the conclusions of
Theorem~\ref{thm:ppr} and Corollary~\ref{cor:all} hold for
\eqref{eq:main}.
\end{corollary}
\begin{proof}
Apply Theorems~\ref{thm:rrp} and~\ref{thm:ppr} and
Corollary~\ref{cor:all}, noting that \(200+125\log601<1000\).
\end{proof}
\end{samepage}

The bound \(20r\) in Theorem~\ref{thm:rrp} improves on the uniform
bound for \(5\le r\le47\). The following table gives the integer
thresholds for \(p\) in Theorems~\ref{thm:rrp} and~\ref{thm:ppr}.
\begin{center}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
\(r\)&3&5&7&11&17&31&101&601\\
\midrule
\(\min\{20r,1000\}\)&---&100&140&220&340&620&1000&1000\\
\(\lceil200+125\log r\rceil\)&338&402&444&500&555&630&777&1000\\
\bottomrule
\end{tabular}
\end{center}

Primitivity is essential in both theorems. Indeed, for coprime
integers \(e,f\ge2\) choose positive integers \(k,l\) such that
\(ek+1=fl\). With \(D=2^e+1\) we have
\[
                  (2D^k)^e+(D^k)^e=(D^l)^f .
\]
This gives an imprimitive integral solution with quotient \(2\) for
either signature when \(p\ne r\).

\subsection{Proof strategy}
We use the spectral inequality of OpenAI~\cite{Lean} in the form
of Mok and Zheng~\cite[Theorem~5]{MZ}. In Section~\ref{sec:height}
we give a common passage from this inequality to projective heights.
It yields the estimate for three directions used by Mok and
Sahoo~\cite[Lemma~3.1]{MS} and an estimate for four directions
arising from a fourth root, as in the degree-four construction
of~\cite{Lean}. Section~\ref{sec:local} gives the local estimates and
a lower bound for \(h(x/y)\) which takes account of congruences at
the prime above \(r\).

For \eqref{eq:fermat}, the height of \((x^r:y^r:z^p)\) is at least
\(r h(x/y)\). To bound \(p\) we use the valuations of the factors
\(x+\zeta^i y\). In Section~\ref{sec:rrp} we choose three of these
factors simultaneously at all infinite places and obtain \(p<20r\)
when \(z\) is a nonunit. Quadratic and cubic changes of variables
give the uniform bound, together with a congruence argument when
\(z\) is supported at the prime above \(r\).

For \eqref{eq:main}, the height of \((x^p:y^p:z^r)\) is already at
least \(p h(x/y)\). In Section~\ref{sec:ppr} we choose a fourth root
\(U\) of a quotient of two terms. Replacing \(U\) by \(\ii U\), where
\(\ii^2=-1\), interchanges two pairs of directions with different
weights. Averaging the two inequalities gives a positive coefficient
even for \(r=5\).

\section{Heights and spectral inequalities}\label{sec:height}

\subsection{Heights and notation}
In Sections~\ref{sec:height} and~\ref{sec:local} we assume that \(r\)
is an odd prime. The case \(r=2\) of \eqref{eq:main} is treated in
Section~\ref{sec:ppr}. Put
\[
 d=[K:\Q]=r-1,\qquad \varpi=1-\zeta,\qquad
 \rr=\varpi\OO_K,\qquad \gamma=\frac{\log r}{d}.
\]
We use the standard facts that \(r\OO_K=\rr^d\),
\(\OO_K/\rr=\F_r\), that \(K\) is unramified outside \(r\), and
that the roots of unity in \(K\) form \(\mu_{2r}\)
\cite[Chapter~2]{Was}. A bar denotes complex conjugation. Since
\(K/\Q\) is abelian, conjugation commutes with every embedding of \(K\).
We write \(\N\) for the absolute norm of an ideal or the field norm
of an element, according to the argument.

At a place \(v\) of a number field \(E\)
above a place \(v_0\) of \(\Q\), put
\[
 n_v=\frac{[E_v:\Q_{v_0}]}{[E:\Q]},\qquad
 \nu_v(u)=-\log|u|_v .
\]
We set \(\nu_v(0)=+\infty\).
At \(v\mid\ell\) we take \(|\ell|_v=\ell^{-1}\), and at infinity
we use the ordinary absolute value. In particular \(n_\rr=1\) in
\(K\) and \(\nu_\rr(\varpi)=\gamma\).
For a nonzero tuple \(P=(a_0,\ldots,a_m)\) put
\[
 h(P)=\sum_v n_v\log\max_i|a_i|_v,\qquad h(a)=h(a:1).
\]
These quantities are unchanged on extending the field of computation.
The product formula makes \(h(P)\) invariant under common scaling.

For either equation let \((x,y,z)\) be a nontrivial primitive solution.
Write \((e,f)=(r,p)\) in \eqref{eq:fermat} and \((e,f)=(p,r)\) in
\eqref{eq:main}. We put
\[
 A=x^e,\quad B=y^e,\quad C=z^f=A+B,\qquad
 t=x/y,\quad h=h(t)=h(x:y),\quad H=h(A:B:C).
\]
Then \(H\ge eh\), and \(h>0\) if \(t\notin\mu(K)\) by Kronecker's
theorem. A prime ideal dividing two of \(x,y,z\) divides the third,
so their principal ideals are pairwise coprime. For \(J=A,B,C\) put
\[
 M_v=\max(|A|_v,|B|_v,|C|_v),\quad
 \lambda_J(v)=\log(M_v/|J|_v),\quad
 \Lambda_J=\sum_{v\mid\infty}n_v\lambda_J(v).
\]
Each \(\lambda_J\) has weighted sum \(H\). At a finite place
\(M_v=1\), and at most one term is \emph{small}, meaning that
\(\lambda_J(v)>0\). For \(v\mid\ell\ne r\) we have
\begin{equation}\label{eq:multiples}
 \lambda_A(v),\lambda_B(v)\in e\log\ell\cdot\Z_{\ge0},\qquad
 \lambda_C(v)\in f\log\ell\cdot\Z_{\ge0}.
\end{equation}
These inclusions remain valid over any extension of \(K\) with the
above normalization.

\subsection{The spectral input}
We recall the specialization of the spectral inequality to the
interval \([1,2)\) from \cite[Theorem~5]{MZ}. Let \(F/\Q\) be
totally imaginary and Galois, and \(X\in\OO_F^2\) a nonzero row.
At each finite \(v\mid\ell\) choose the rows \(\alpha_v,\delta_v\)
of a matrix in \(\mathrm{SL}_2(\Z)\) and put
\[
    s_v=\frac{\det(\alpha_v,X)}{\det(X,\delta_v)},\qquad
    \det(X,\delta_v)\ne0 .
\]
A jet at \(\ell\) is a map \(D:\overline{\Q}_\ell\to\mathbb C_\ell\)
satisfying
\begin{align*}
 |D(u+w)-D(u)-D(w)|_\ell&\le\max(|u|_\ell,|w|_\ell),\\
 |D(uw)-uD(w)-wD(u)|_\ell&\le|uw|_\ell .
\end{align*}
For finitely supported nonnegative parameters \(w_v,c_v,\eps_v\)
we require
\begin{equation}\label{eq:jetcondition}
       \nu_v(s_v)\ge c_v,\qquad \nu_v(Ds_v)\ge c_v-\eps_v
\end{equation}
for all jets and all inducing embeddings. In particular
\(c_v-\eps_v\) can be negative. The stability requirement is
\begin{equation}\label{eq:stability}
 \frac12\sum_{v\nmid\infty}n_v w_v
 \big(1-2\mathbf 1_{\det(\alpha_v,Z)=0}\big)
 \ge \rho>\tfrac12\qquad(0\ne Z\in F^2)
\end{equation}
with a common \(\rho\).

Let \(L\) be an integral matrix over \(F\) with two columns, containing
each Galois conjugate of \(X\) as a row and ending in two zero rows.
The same row may serve several automorphisms and additional integral
rows are allowed. For every embedding
\(\sigma:F\hookrightarrow\mathbb C\), put
\[
 \Xi_\sigma=I+\sigma(L)^*\sigma(L),\qquad
 J=\tfrac12\av_\sigma\log\det\Xi_\sigma,\qquad
 q_v=-\log\max(|X_1|_v,|X_2|_v).
\]
Here the star denotes conjugate transpose and the average is uniform.
Set
\begin{align*}
 S_v&=\av_\sigma\left(\tfrac14\log\det\Xi_\sigma+
       \tfrac12\log(\alpha_v\Xi_\sigma^{-1}\alpha_v^{\mathsf t})\right),\\
 \psi_v&=\int_1^2\min\{u w_v,2c_v-u w_v,c_v-\eps_v\}\frac{du}{u^2}.
\end{align*}
Under \eqref{eq:jetcondition} and \eqref{eq:stability}, the cited theorem gives
\begin{equation}\label{eq:matrix}
 \sum_{v\nmid\infty}n_v(\psi_v+q_v-w_vS_v)
 \le \tfrac12J+\kappa,\qquad
 \kappa=\log(4/\pi)-\gamma_{\rm E}<-0.335 ,
\end{equation}
where \(\gamma_{\rm E}\) is Euler's constant.

\subsection{Passage to projective heights}
Let \(E\) be a totally imaginary number field with Galois closure
\(F\), and let \(W\in E^2\) be a nonzero row. Denote by
\(\norm{\cdot}_\circ\) a norm on \(\mathbb C^2\) invariant under
complex conjugation, and by \(h_\circ\) the height obtained by using
this norm at infinity and the maximum norm at the finite places.
Choose the local data for \(W\) over \(E\), with the slope defined
as above using \(W\) in place of \(X\). Set
\[
 w_v=\beta_v c_v,\quad \tfrac12<\beta_v<1,\quad
 \mass=\sum_{v\nmid\infty}n_v c_v,\qquad
 L_v=\int_1^2(\eps_v-|1-\beta_v u|c_v)_+\,\frac{du}{u^2},
\]
where \(a_+=\max(a,0)\).

\begin{lemma}\label{lem:passage}
Suppose \eqref{eq:jetcondition} holds over \(E\) and
\eqref{eq:stability} holds after pulling the data back to \(F\).
Suppose that, as \(R\to\infty\), there are nonzero integral
rows \(X_R=\lambda_R W\in\OO_F^2\), \(\lambda_R\in F^\times\), and matrices \(L_R\) as
in \eqref{eq:matrix} for which, at every embedding \(\sigma\) of \(F\),
\[
 R^{-1}\norm{\sigma(X_R)}_\circ\longrightarrow1,\qquad
 R^{-2}\Xi_\sigma\longrightarrow G_0
\]
with a fixed positive definite real symmetric matrix \(G_0\).
If for every \(v\) with \(c_v>0\) we have
\[
 \tfrac14\log\det G_0+
 \tfrac12\log(\alpha_vG_0^{-1}\alpha_v^{\mathsf t})
      =\log(1/(2\beta_v^2)),
\]
then
\begin{equation}\label{eq:projective}
 \sum_{v\nmid\infty}n_v\big((2\beta_v-1)c_v-L_v\big)
 \le h_\circ(W)+\tfrac14\log\det G_0+\kappa .
\end{equation}
\end{lemma}
\begin{proof}
The slopes are unchanged by common scaling. The normalized sums
of the local terms are preserved on passing to \(F\). Applying
\eqref{eq:matrix} to \(X_R,L_R\), we have
\begin{align*}
 \tfrac12J&=\log R+\tfrac14\log\det G_0+o(1),\\
 \sum_{v\nmid\infty}n_vq_v
 &=\av_\sigma\log\norm{\sigma(X_R)}_\circ-h_\circ(W)
   =\log R-h_\circ(W)+o(1).
\end{align*}
The second identity uses the product formula for \(\lambda_R\).
The expression defining \(S_v\) is invariant under positive scalar
multiplication of \(\Xi_\sigma\). Thus \(S_v\) tends to
\(\log(1/(2\beta_v^2))\) when \(c_v>0\). Splitting at \(1/\beta_v\)
gives
\[
 \int_1^2\min\{\beta_v u,2-\beta_v u\}\frac{du}{u^2}
       =2\beta_v-1+\beta_v\log(1/(2\beta_v^2)).
\]
The third entry \(c_v-\eps_v\) in the minimum defining \(\psi_v\)
subtracts precisely \(L_v\) from \(c_v\) times this integral. For
\(c_v=0\) we still have \(\psi_v=-L_v\). Although the support of
\(q_v\) may depend on \(R\), the product formula above evaluates
the entire sum \(\sum_{v\nmid\infty}n_vq_v\) for each \(R\).
The remaining local parameters have fixed finite support. Thus,
after cancelling \(\log R\), we may pass to the limit in
\eqref{eq:matrix}.
\end{proof}

\subsection{Three directions}
Let \(E\) be a totally imaginary number field. For a row \(W=(W_1,W_2)\)
over \(E\) with \(W_1W_2(W_1+W_2)\ne0\) use the maximum norm
\(\norm{W}_v\). Define \(h_*(W)\) by replacing this norm at the infinite
places in \(h(W)\) by the square root of
\[
 \norm{W}_{*,v}^2=\frac{|W_1|_v^2+|W_2|_v^2+|W_1+W_2|_v^2}{3}.
\]
For every finite \(v\) choose rows \(\alpha_v,\delta_v\) of a matrix
in \(\mathrm{SL}_2(\Z)\), with
\(\alpha_v\in\{(1,0),(0,1),(1,-1)\}\), and put
\[
 s_v=\frac{\det(\alpha_v,W)}{\det(W,\delta_v)},\qquad
 |\det(W,\delta_v)|_v=\norm{W}_v .
\]
We refer to the three linear forms \(W_1,W_2,W_1+W_2\) as the
three directions. The allowed choices of slope include
\begin{equation}\label{eq:slopes}
  \frac{W_2}{W_1},\qquad -\frac{W_1}{W_2},\qquad
  -\frac{W_1+W_2}{W_2}.
\end{equation}
Indeed the respective second rows are \((0,1),(-1,0),(1,0)\).
If the numerator has absolute value strictly less than the maximum
norm, the displayed denominator is maximal. For weight zero we may
always choose one of the first two ratios with maximal denominator.
Put
\[
 \beta=2^{-1/2}(3/4)^{1/8},\qquad g=2\beta-1 .
\]
Use \(\beta_v=\beta\) at all finite places.

\begin{lemma}[{\cite[Lemma~3.1]{MS}}]\label{lem:spec}
With these choices, assume \eqref{eq:jetcondition} and suppose that
\begin{equation}\label{eq:stable}
                  \mass>2h(W)+2\log2+3/2 .
\end{equation}
Then
\begin{equation}\label{eq:spec}
 g\mass\le h_*(W)+\tfrac12\log[E:\Q]-0.0609+
              \sum_{v\nmid\infty} n_v L_v .
\end{equation}
\end{lemma}

\begin{proof}
Let \(F\) be the Galois closure of \(E\), and put \(D_0=[E:\Q]\).
For each allowed row \(\alpha\),
\[
 \sum_{\substack{v\nmid\infty\\\alpha_v=\alpha}}n_v c_v
 \le\sum_{v\nmid\infty} n_v
     \log\frac{\norm{W}_v}{|\det(\alpha,W)|_v}
 \le h(W)+\log2.
\]
Indeed the finite summands are nonnegative and the infinite ones
are at least \(-\log2\). Now use the product formula. A line
contains at most one of the three rows. The stability expression
in \eqref{eq:stability} is therefore at least
\(\beta(\mass-2h(W)-2\log2)/2>1/2\), by \eqref{eq:stable}
and \(\beta>2/3\).

We now choose the rows of \(L_R\). Put
\[
 G=\begin{pmatrix}2&-1\\-1&2\end{pmatrix},
 \qquad \norm{V}_*^2=VG^{-1}V^* .
\]
The scalars \(\lambda\in E\) for which \(\lambda W\) is integral
form a fractional ideal. Its image under one embedding from each
complex conjugate pair is a full lattice in \(\mathbb C^{D_0/2}\).
As \(R\to\infty\), choose \(\lambda_R\) from this ideal by approximating
the tuple of targets \(R/\norm{\tau(W)}_*\) to bounded additive error.
The conjugate targets agree, so \(X_R=\lambda_R W\) satisfies
\[
        R^{-1}\tau(X_R)\longrightarrow
        V_\tau=\frac{\tau(W)}{\norm{\tau(W)}_*}
           \qquad(\tau:E\hookrightarrow\mathbb C).
\]
Take the \(D_0\) conjugate rows of \(X_R\) in \(F\), one for each
embedding of \(E\). Every automorphism of \(F\) restricts to one such
embedding and the same row may serve several automorphisms, as allowed
in \cite[Section~3.2]{MZ}. Under each \(\sigma\) the rows are permuted.
Their Gram matrix, divided by \(R^2\), therefore tends to
\(P=\sum_\tau V_\tau^*V_\tau\). This matrix is real symmetric by
conjugate pairing. By Cauchy--Schwarz,
\(|V_\tau b|^2\le(V_\tau G^{-1}V_\tau^*)b^*Gb=b^*Gb\)
for every column \(b\), whence \(P\le D_0G\).

Choose a real two by two matrix \(Y\) with
\(Y^{\mathsf t}Y=D_0G-P\). Append the two rows of \(RY\) rounded
entrywise to integers and then two zero rows. This gives
\(R^{-2}\Xi_\sigma\to G_0=D_0G\). Since \(\det G=3\) and
\(\alpha G^{-1}\alpha^{\mathsf t}=2/3\) for each allowed row,
the expression in Lemma~\ref{lem:passage} is
\(\tfrac14\log(4/3)=\log(1/(2\beta^2))\).
Now \eqref{eq:projective} with \(h_\circ=h_*\) gives
\eqref{eq:spec}, since \(\tfrac14\log3+\kappa<-0.0609\).
\end{proof}

\subsection{Four directions}
Let \(U^4\in K^\times\) with \(U^4\ne1\), let \(\ii^2=-1\), and
put \(E=K(\ii,U)\). For \(V=U,\ii U\) use the rows
\[
                       W(V)=(1+V,\ii(1-V)).
\]
For a row \(W\), define \(h_2(W)\) by replacing the maximum norm at
infinity in \(h(W)\) by the Euclidean norm. Our four first rows
\(\alpha_v\) are
\[
 \mathcal A=\{(1,0),(0,1)\},\qquad
 \mathcal D=\{(1,1),(1,-1)\}.
\]
Write \(b_{\rm a}=2^{-1/2}\), \(b_{\rm d}=2^{-3/4}\), and let \(\beta_v\)
be \(b_{\rm a}\) on \(\mathcal A\) and \(b_{\rm d}\) on \(\mathcal D\).
Use the weights \(w_v=\beta_v c_v\).

\begin{lemma}\label{lem:four}
For either \(V\), suppose the choices for \(W(V)\) satisfy
\eqref{eq:jetcondition} over \(E\) and \eqref{eq:stability} after pullback to
its Galois closure. Then
\begin{equation}\label{eq:four}
 \sum_{v\nmid\infty}n_v\big((2\beta_v-1)c_v-L_v\big)
       \le h_2(W(V))+\tfrac12\log(4d)+\kappa .
\end{equation}
\end{lemma}
\begin{proof}
Let \(F\) be the Galois closure of \(E\).
For each embedding \(\tau:K\hookrightarrow\mathbb C\), choose a
fourth root \(u_\tau\) of \(\tau(U^4)\). Put
\(N_\tau=\sqrt{2(1+|u_\tau|^2)}\), the Euclidean norm of each \(W(V)\)
above \(\tau\). Choose nonzero \(\lambda_R\in K\), as \(R\to\infty\),
with \(\lambda_R,\lambda_R U\) integral and
\[
                  \tau(\lambda_R)=R/N_\tau+O(1)
                       \quad\text{for every }\tau .
\]
Indeed the allowed scalars, including zero, form a nonzero integral
ideal of \(K\). Its image under one embedding from each conjugate
pair is a full lattice, and conjugate targets agree.

Take \(X_R=\lambda_R W(V)\). For each \(\tau\) take all eight rows
\[
       \tau(\lambda_R)\big(1+\xi u_\tau,\ \pm\ii(1-\xi u_\tau)\big),
                           \qquad \xi\in\mu_4 .
\]
These rows have entries in \(\OO_F\), since each \(u_\tau\) is a
conjugate of \(U\) up to a fourth root of unity. Together they
contain all conjugates of \(X_R\), even if \([E:K]<8\). Append two
zero rows to form \(L_R\). The rows are permuted as a multiset under
every embedding of \(F\). The two signs cancel the off-diagonal
entries of the Gram matrix, and the four roots give equal diagonal
entries. Thus
\[
 \Xi_\sigma=\left(1+4\sum_\tau|\tau(\lambda_R)|^2N_\tau^2\right)I,
 \qquad R^{-2}\Xi_\sigma\longrightarrow 4d I.
\]
For \(G_0=4d I\) the expression in Lemma~\ref{lem:passage} is
\(\tfrac12\log\norm{\alpha_v}_2^2\), equal to zero on \(\mathcal A\)
and \(\tfrac12\log2\) on \(\mathcal D\). These are precisely the
two values of \(\log(1/(2\beta_v^2))\). Applying
\eqref{eq:projective} with \(h_\circ=h_2\) proves \eqref{eq:four}.
\end{proof}

\section{Local estimates and height lower bounds}\label{sec:local}

\subsection{The different and the jet bounds}
For a finite place \(v\mid\ell\) with absolute ramification index
\(e_v\) and different exponent \(b_v\), measured in powers of the
maximal ideal, \cite[Lemma~6]{MZ} gives for integral \(s\ne0\)
\begin{equation}\label{eq:jet}
 \nu_v(Ds)\ge-\frac{b_v}{e_v}\log\ell,\qquad
 \nu_v(Ds)\ge\nu_v(s)-\frac{b_v+1}{e_v}\log\ell .
\end{equation}
We may use any field containing \(s\). The different bound
\(b_v\le e_v-1+e_v\ord_\ell(e_v)\) follows by taking the derivative
of an Eisenstein polynomial over the maximal unramified subfield
\cite[Chapter~III]{Serre}. Thus it suffices to take
\begin{equation}\label{eq:eps}
             \eps_v=(1+\ord_\ell e_v)\log\ell
\end{equation}
at a ramified place or a place with \(c_v>0\). At an unramified
place with \(c_v=0\) the first inequality in \eqref{eq:jet} permits
\(\eps_v=0\). At a tame place the second gives
\(\nu_v(Ds)\ge\nu_v(s)-\log\ell\).

For the different bound, the leading term of the derivative at a
uniformizer has valuation \((\ord_\ell(e_v)+1-1/e_v)\log\ell\).
The valuations of its nonzero terms, divided by \(\log\ell\), are
distinct modulo \(\Z\), so the term of least valuation is unique.

On integral elements the jet laws give ordinary differentiation
modulo the valuation ring of \(\mathbb C_\ell\). In particular, for a
local unit \(u\) we have \(D(u^{-1})\equiv-u^{-2}D(u)\) modulo that
ring. We will use this identity also when the derivative has negative
valuation. All slopes are unchanged by common scaling of the row.
Dividing the product rule by the product gives the logarithmic form
\begin{equation}\label{eq:logjet}
 \frac{D(uv)}{uv}\equiv\frac{Du}{u}+\frac{Dv}{v}
        \pmod{\OO_{\mathbb C_\ell}}\qquad(uv\ne0).
\end{equation}
This congruence follows directly from the defining jet inequality,
even if \(u\) or \(v\) is nonintegral.

\subsection{Bounds for the local integrals}
Integration of the constant \(\eps_v\), or of the full triangle
with \(u^{-2}\le1\) on \([1,2]\), gives
\begin{equation}\label{eq:loss}
           L_v\le\eps_v/2,\qquad
           L_v\le\eps_v^2/(\beta_vc_v)\quad(c_v>0).
\end{equation}
For \eqref{eq:main} we shall also need a sharper estimate when the
fixed exponent is small. For \(c_v>0\) and
\(\delta=\eps_v/c_v\le1/m<1\), substitute \(s=\beta_vu-1\) and enlarge
the interval of integration to the full support of the triangle.
This gives
\begin{equation}\label{eq:sharp}
 \frac{L_v}{c_v}\le
 \beta_v\int_{-\delta}^{\delta}\frac{\delta-|s|}{(1+s)^2}\,ds
       =-\beta_v\log(1-\delta^2)\le-\beta_v\log(1-m^{-2}).
\end{equation}
Define
\begin{equation}\label{eq:a}
 a_m=(b_{\rm a}+b_{\rm d})\left(1+\tfrac12\log(1-m^{-2})\right)-1.
\end{equation}
When the same \(c_v\) is used once on an axis and once on a diagonal, the
average of \((2\beta_v-1)c_v\) is at least \(a_m c_v\). At places
satisfying \eqref{eq:sharp}, the same lower bound holds after
subtracting \(L_v\). We shall use the estimates
\begin{equation}\label{eq:nums}
 \begin{aligned}
  0.2751<a_5<0.276,\qquad
  0.288<a_m<0.302 &\quad(m\ge7),\\
  0.3017<a_m<0.302 &\quad(m\ge337).
 \end{aligned}
\end{equation}
They follow from monotonicity and evaluation at \(5,7,337\) and
the limit as \(m\) tends to infinity.

\subsection{The contribution at infinity}
Recall the notation \(t=x/y\), \(h=h(t)\) and \(A+B=C\) of
Section~\ref{sec:height}. The condition \(t\bar t=1\) is equivalent
to \(|t|_v=1\) at one, and hence at every, infinite place.

\begin{lemma}\label{lem:real}
If \(t\bar t\ne1\), then \(h\ge(\log2)/3\) and \(\Lambda_C\le2h\).
If \(t\bar t=1\), then \(\Lambda_A,\Lambda_B\le\log2\).
\end{lemma}
\begin{proof}
Put \(a=t\bar t\). Its conjugates are the positive numbers
\(|t|_v^2\) since \(K/\Q\) is abelian. If \(a=1\), the two
moduli \(|A|_v,|B|_v\) agree at infinity, giving the asserted upper
bounds there. If \(a\ne1\), put \(u_v=\min(|a|_v,|a|_v^{-1})\)
at infinity. Then
\[
 \frac{|a(1-a)|_v}{\max(1,|a|_v)^3}=u_v(1-u_v)\le1/4 .
\]
The corresponding finite quotients are at most one. Hence
\(\log4\le3h(a)\le6h\). The reverse triangle inequality gives
\[
 \lambda_C(v)\le-\log(1-u_v^{e/2})
       \le\log\frac{\max(1,|a|_v)}{|1-a|_v}
          \qquad (v\mid\infty).
\]
The last expression sums over all places to \(h(a)\) and is
nonnegative at finite places. This gives \(\Lambda_C\le2h\).
\end{proof}

\subsection{A lower bound from Frobenius}
A congruence at \(\rr\) strengthens the following bound. This
improvement will be used in Section~\ref{sec:rrp} when all the
prime divisors of \(z\) lie above \(r\).

\begin{lemma}\label{lem:frob}
Suppose \(t\notin\mu(K)\). Take \(\ell=5\) if \(r\ne5\) and
\(\ell=7\) if \(r=5\), and put \(k=\ell^2\). Let \(s=\xi t\) for
\(\xi\in\mu(K)\), and let \(n\ge0\) be an integer. If \(n>0\),
suppose that \(s\equiv1\bmod\rr^n\) in \(\OO_{K,\rr}\). Then
\begin{equation}\label{eq:frob}
 h\ge\frac{\log((k+1)/4)}{2(\ell+1)}
        +\frac{k n\gamma}{(k+1)(\ell+1)} .
\end{equation}
In particular \(h\ge c_0=\log(13/2)/12>0.15598\) in all cases.
When \(r\ne5\) the bound in \eqref{eq:frob} is
\(h\ge c_0+(25/156)n\gamma\).
\end{lemma}
\begin{proof}
Since \(\ell\) is unramified and \(K/\Q\) is abelian, the
automorphism \(\sigma(\zeta)=\zeta^\ell\) induces Frobenius at
every prime above \(\ell\). Put
\[
 u=s^\ell,\qquad w=\sigma(s),\qquad
 P_v=\max(1,|u|_v)\max(1,|w|_v).
\]
We have \(u\ne\pm w\) since \(h(u)=\ell h>h=h(w)\).
At each finite place \(|u\pm w|_v\le P_v\). If \(v\mid\ell\),
reducing \(s\) or \(1/s\) according to integrality gives
\(|u-w|_v\le P_v/\ell\). Indeed, in the second case we use
\(|u-w|_v=|uw|_v|u^{-1}-w^{-1}|_v\).
If \(n>0\), the unique prime \(\rr\) is fixed by \(\sigma\),
so \(u,w\) are both congruent to one modulo \(\rr^n\). Thus
\(|u-w|_\rr\le r^{-n/d}P_\rr\).

At infinity \(|u-w|_v^2+|u+w|_v^2\le4P_v^2\). Maximizing the
product when the two squares are in ratio \(k:1\) gives
\[
 |u-w|_v^k|u+w|_v\le(2P_v)^{k+1}
                k^{k/2}(k+1)^{-(k+1)/2}.
\]
Since \(\sum_v n_v\log P_v=(\ell+1)h\) and \(n_\rr=1\), the
product formula for \((u-w)^k(u+w)\) yields
\begin{align*}
 0 &\le (k+1)(\ell+1)h+(k+1)\log2+\tfrac k2\log k\\
   &\qquad-\tfrac{k+1}2\log(k+1)-k\log\ell-kn\gamma .
\end{align*}
Now \((k/2)\log k=k\log\ell\), proving \eqref{eq:frob}.
The first term on its right is \(c_0\) for \(\ell=5\) and
\(\log(25/2)/16>c_0\) for \(\ell=7\).
\end{proof}

\subsection{Numerical estimates}\label{sec:decimal}
The decimal inequalities used in the proofs follow from rational
bounds. Taking eighth, second and fourth powers, respectively, gives
\[
\begin{gathered}
   0.68213080091068<\beta<0.68213080091069,\\
   0.70710678<b_{\rm a}<0.70710679,\qquad
   0.59460355<b_{\rm d}<0.59460356 .
\end{gathered}
\]
For each positive rational argument of a logarithm, write it as
\(2^k v\) with \(1\le v\le2\) and put \(w=(v-1)/(v+1)\).
The series for \(\log((1+w)/(1-w))\) gives
\[
  0\le\log v-2\sum_{j=0}^{15}\frac{w^{2j+1}}{2j+1}
       \le\frac{2w^{33}}{33(1-w^2)} .
\]
The same bounds at \(v=2\) give an interval for \(\log2\).
For the constant in \eqref{eq:matrix}, it suffices to use
\(\pi>3.14159\) and
\[
     \gamma_{\rm E}>
     \sum_{j=1}^{100}\frac1j-\log100-\frac1{200}>0.5772 .
\]
The first inequality follows by bounding the integral of \(1/x\)
on each interval \([j,j+1]\), \(j\ge100\), by the trapezoidal rule
and passing to the limit.
In particular \(\kappa+\frac14\log3<-0.0609\). In
Section~\ref{sec:five} we also use \(2+\sqrt3>3.73\) and
\((1+\sqrt5)/2>1.618\).

\section{The equation of signature \texorpdfstring{\((r,r,p)\)}{(r,r,p)}}\label{sec:rrp}

In this section \(r\ge5\) and \(p\) is any prime unless otherwise
specified. Suppose that \((x,y,z)\) is a nontrivial primitive solution
of \eqref{eq:fermat}. Here \(A=x^r\), \(B=y^r\) and \(C=z^p\).
Thus \(H\ge h(A:B)=rh\). If \(t\) is a root of unity, then
\(t^r=\pm1\). The negative sign gives \(z=0\). For the positive
sign, \(x,y\) are units by coprimality and \(z^p=2y^r\) has
order one at every prime above \(2\), which is impossible. Hence
\(h>0\) by Kronecker's theorem.

\subsection{Cyclotomic factors}
For \(i\in\Z/r\Z\) put \(F_i=x+\zeta^i y\). We have
\begin{equation}\label{eq:factor}
                         \prod_{i=0}^{r-1} F_i=z^p.
\end{equation}
Since \(xyz\ne0\), none of the factors vanishes.
\begin{lemma}\label{lem:factor}
A prime ideal \(\LL\ne\rr\) dividing \(z\) divides exactly one
\(F_i\), and then \(\ord_{\LL} F_i=p\ord_{\LL}z\).
If \(\rr\mid z\), exactly one factor has order
\begin{equation}\label{eq:n}
               n=p\ord_\rr z-(r-1)\ge2
\end{equation}
at \(\rr\), and all other factors have order one.
\end{lemma}
\begin{proof}
For distinct \(i,j\) the difference \(F_i-F_j=(\zeta^i-\zeta^j)y\)
is a unit at every \(\LL\ne\rr\) dividing \(z\), since \(y\) is a
unit there. This proves the first assertion by \eqref{eq:factor}.

If \(\rr\mid z\), then all \(F_i\) reduce to \(x+y\equiv0\bmod\rr\),
and \(y\) is a local unit. Since \(\zeta=1-\varpi\), we have
\[
 \frac{F_i}{\varpi y}\equiv\frac{x+y}{\varpi y}-i\pmod{\rr}
                         \quad\text{in }\OO_{K,\rr}.
\]
As \(i\) runs through \(\Z/r\Z\), the right side runs through
\(\F_r\). Precisely one quotient vanishes in the residue field.
Summing the orders proves \eqref{eq:n}. This calculation applies
also when \(p=r\).
\end{proof}

Set \(b=\gamma\) if \(\rr\mid z\), and \(b=0\) otherwise.
For all \(i\), coprimality and the triangle inequality give
\begin{equation}\label{eq:norm}
                d^{-1}\log|\N F_i|\le h+\log2 .
\end{equation}
If \(\LL\ne\rr\) divides \(z\), then \(\zeta\bmod\LL\) has order
\(r\). Hence \(\N\LL\ge r+1\), and Lemma~\ref{lem:factor} gives
\begin{equation}\label{eq:ordinary}
                   p\gamma\le h+\log2.
\end{equation}
If \(\rr\mid z\), using \eqref{eq:n} in \eqref{eq:norm} instead
gives \(h+\log2\ge(p-r+1)\gamma\). In particular, whenever \(z\)
is a nonunit,
\begin{equation}\label{eq:lower-factor}
                 h-b\ge(p-r)\gamma-\log2 .
\end{equation}

\subsection{The choice at infinity}
At an infinite place \(v\), write \(m_v=\max(|x|_v,|y|_v)\). Define
\[
        D_i=\sum_{v\mid\infty}n_v\log\frac{m_v}{|F_i|_v}
            = h-d^{-1}\log|\N F_i|.
\]
The equality uses \((x,y)=\OO_K\).

\begin{lemma}\label{lem:angles}
There are three distinct indices \(i,j,k\) with
\[
                    D_i+D_j+D_k\le3\log2 .
\]
\end{lemma}
\begin{proof}
At each of the \(d/2\) infinite places discard an index minimizing
\(|F_i|_v\), breaking ties arbitrarily. The set \(I\) of indices
never discarded has size at least \((r+1)/2\ge3\).

Fix an embedding at \(v\). The \(r\) points \(-\zeta^i\) on the unit
circle are equally spaced, and the discarded point at \(v\) was a
nearest one to the argument of \(t\). Order the points indexed by
\(I\) by angular distance from that argument. The \(a\)-th distance
is at least \(a\pi/r\). Indeed, a smaller distance would place
\(a\) retained points and the discarded nearest point in an open arc
of length \(2a\pi/r\), which contains at most \(a\) points.

At angle \(\phi\in[0,\pi]\), the square of \(|F_i|_v/m_v\) has
the form \(1+\rho^2-2\rho\cos\phi\) with \(0\le\rho\le1\).
Its minimum in \(\rho\) is \(\sin^2\phi\) for \(\phi\le\pi/2\)
and one otherwise. Therefore
\[
 \sum_{i\in I}\log\frac{m_v}{|F_i|_v}
 \le -\sum_{a=1}^{d/2}\log\sin\frac{a\pi}{r}
 =\frac d2\log2-\frac12\log r ,
\]
where the last identity follows from
\(\prod_{a=1}^{r-1}|1-\zeta^a|=r\). Averaging over \(v\) shows that
the mean of \(D_i\) for \(i\in I\) is less than \(\log2\). Take the
three smallest values.
\end{proof}

\subsection{The bound \texorpdfstring{\(20r\)}{20r}}
\begin{proposition}\label{prop:linear}
If \(z\) is a nonunit, then \(p<20r\).
\end{proposition}
\begin{proof}
Suppose that \(p\ge20r\). Choose \(i,j,k\) as in
Lemma~\ref{lem:angles} and use the row over \(K\)
\[
 W=\big((\zeta^j-\zeta^k)F_i,\,(\zeta^k-\zeta^i)F_j\big).
\]
The sum of the coordinates is \(-(\zeta^i-\zeta^j)F_k\).
At infinity all three absolute values are at most \(4m_v\).
The minimum valuation of the three terms is zero away from \(\rr\)
and \(\gamma+b\) at \(\rr\), by Lemma~\ref{lem:factor}. Hence,
writing \(s=h-b\), we have
\begin{equation}\label{eq:row}
                  h(W),\,h_*(W)\le s+\log4-\gamma .
\end{equation}

At a finite place at most one direction has valuation greater than
the common minimum. Use that direction in \eqref{eq:slopes}, with
\(c_v\) equal to the excess, and put \(c_v=0\) in case of equality
of all three valuations. For \(F_i\) the weighted sum of these
excesses is \(d^{-1}\log|\N F_i|-b=s-D_i\), since the coefficients
of all three factors have the same valuation at every finite place.
Thus
\[
              \mass=3s-D_i-D_j-D_k\ge3s-3\log2 .
\]
By \eqref{eq:lower-factor}, \(s\ge19r\gamma-\log2>10\).
Consequently
\[
 \mass-2h(W)-2\log2-3/2
       \ge s-9\log2+2\gamma-3/2>0 .
\]

At \(\rr\) take \(\eps_v=\log r\) by tameness. At any other
place with \(c_v>0\) we have \(c_v\ge p\log\ell\) by
Lemma~\ref{lem:factor}. Taking \(\eps_v=\log\ell\), we obtain
\(L_v\le c_v/(\beta p^2)\) from \eqref{eq:loss}. All other places
are unramified with weight zero. Put
\[
                     g_p=g-\frac{1}{\beta p^2}.
\]
Lemma~\ref{lem:spec} and \eqref{eq:row} give
\[
 (3g_p-1)s
 \le 3g_p\log2+\log4-\gamma+\tfrac12\log(rd)-0.0609 .
\]
Since \(p\ge100\), we have \(3g_p-1>0.0923\) and \(g_p<0.365\).
Use \(s\ge19(\log r+\gamma)-\log2\) and \(d<r\). With
\(u=19\cdot0.0923\) this gives
\begin{equation}\label{eq:contralinear}
 (u-1)\log r+(u+1)\gamma
   <(3\cdot0.365+2+0.0923)\log2-0.0609 .
\end{equation}
For \(r\ge19\) the first term alone exceeds the right side by more
than \(0.0708\). For the smaller primes the table gives lower bounds
for the left side minus the right side of \eqref{eq:contralinear}.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
\(r\)&5&7&11&13&17\\
\midrule
Lower bound&\(0.1726\)&\(0.2113\)&\(0.3192\)&\(0.3734\)&\(0.4746\)\\
\bottomrule
\end{tabular}
\end{center}
This contradicts \eqref{eq:contralinear} in every case.
\end{proof}

\subsection{A quadratic change of variables}

\begin{proposition}\label{prop:quad}
Suppose that \(t\bar t=1\), \(r\ge29\) and \(H>46\). Then
\begin{equation}\label{eq:quad}
 \left(0.04639-\frac{4.4}{r^2}\right)H<
 \begin{cases}
   \tfrac12\log r+1.86 &\text{if }z\in\OO_K^\times,\\
   \tfrac34\log r+1.86 &\text{if }\rr\mid z,\\
   \log r+1.86 &\text{otherwise}.
 \end{cases}
\end{equation}
\end{proposition}
\begin{proof}
Take \(T^2=B/C\), \(E=K(T)\) and
\[
                 W=(1-T,2T),\qquad W_1+W_2=1+T.
\]
All three terms are nonzero since \(1-T^2=A/C\) and \(ABC\ne0\).
We have \([E:\Q]\le2d\) and \(2h(T)=h(B:C)\le H\). In particular
\(h(W)\le H/2+\log2\). All local sums below are over \(E\).

\smallskip
\noindent\emph{The modified height.}
At infinity \(\norm{W}_{*,v}^2=2/3+2|T|_v^2\). At a finite place
the norm is at most \(\max(1,|T|_v)\). To refine this estimate put
\[
                 \eta=\sum_{\substack{v\mid2\\\lambda_A(v)>0}}
                             n_v\log2 .
\]
At a place in this sum, \(T\) is a unit and the valuations of
\(1-T\) and \(1+T\) sum to \(\lambda_A(v)\ge r\log2\).
If they were equal, both would exceed \(\log2\), contrary to
\(\nu_v(2T)=\log2\). Their minimum therefore equals \(\log2\),
the valuation of the difference. Hence \(\norm{W}_v=1/2\), and
\begin{equation}\label{eq:dyadic}
                h_*(W)\le H/2+\tfrac12\log(8/3)-\eta .
\end{equation}

\smallskip
\noindent\emph{The weights.}
If \(B\) is small, \(1-T\) is a unit, so use \(2T/(1-T)\) with
\(c_v=\lambda_B(v)/2\). If \(A\) is small, take the direction
\(1-T\) or \(1+T\) with greater valuation and divide by \(2T\)
as in \eqref{eq:slopes}. Outside \(2\) the smaller valuation is zero,
and above \(2\) it is \(\log2\), as just proved. This permits
\(c_v=(\lambda_A(v)-2\nu_v(2))_+\). Use \(c_v=0\) elsewhere.
As \(|A|_v=|B|_v\) at infinity, we have
\(\lambda_A(v)=\lambda_B(v)\le\log2\) there. Thus
\[
             \mass\ge\tfrac32H-\tfrac32\log2-2\eta .
\]
Since \(\eta\le\log2\), the difference between the two sides
of \eqref{eq:stable} is at least \(H/2-(15/2)\log2-3/2>0\).

\smallskip
\noindent\emph{Places away from \(r\).}
Above \(2\), \(e_v\) divides two. By \eqref{eq:eps} and
\eqref{eq:loss} the total weighted loss is at most \(\log2\).
At \(v\mid\ell\) with \(\ell\nmid2r\) the extension is tame. For
positive weights take \(\eps_v=\log\ell\). By \eqref{eq:multiples}
and \eqref{eq:loss},
\[
 L_v\le\frac{(\log\ell)^2}{\beta c_v}
 \le
 \begin{cases}
 \lambda_A(v)/(\beta r^2)&\text{if }A\text{ is small},\\
 2\lambda_B(v)/(\beta r^2)&\text{if }B\text{ is small}.
 \end{cases}
\]
Their total contribution is at most \(3H/(\beta r^2)\).

If none of \(A,B,C\) is small at such a place, \(T\) is a square
root of a unit in odd residue characteristic. The extension is
unramified there. If \(C\) is small, put \(R=1/T\). We have
\(\nu_v(R)=\lambda_C(v)/2\ge(p/2)\log\ell\ge\log\ell\).
By \eqref{eq:jet}, \(DR\) is integral. The slope
\(2T/(1-T)=2/(R-1)\) has integral derivative since \(R-1\) is a
unit. Both cases allow \(c_v=\eps_v=0\).

\smallskip
\noindent\emph{Places above \(r\).}
Conjugation fixes \(\rr\), so \(t\bar t=1\) gives
\(\ord_\rr x=\ord_\rr y\). Both orders are zero by coprimality.
Thus \(c_v=0\) at every \(v\mid r\). The extension is tame and
\(\eps_v=\log r\) always suffices. Write
\(\Delta_r=\sum_{v\mid r}n_v L_v\), so \(\Delta_r\le\tfrac12\log r\).

If \(\rr\mid z\), put \(m=\ord_\rr z\). By Lemma~\ref{lem:factor},
\(pm\ge r+1\), whence
\[
 \nu_v(R)=\frac{pm}{2d}\log r\ge\tfrac12\log r,\qquad
 \nu_v(DR)\ge-\tfrac12\log r .
\]
The inverse rule for the unit \(R-1\) gives the same lower bound for
the derivative of \(2/(R-1)\). We can therefore take
\(\eps_v=\tfrac12\log r\), giving \(\Delta_r\le\tfrac14\log r\).

If \(z\) is a unit, \(T^2=(1+t^r)^{-1}\) is a local unit.
Since \(\nu_v(Dt)\ge-\log r\), the element \(rt^{r-1}Dt\)
is integral. The product rule modulo the valuation ring shows that
\(D(t^r)\) is integral. The inverse rule gives the same assertion
for \(D(T^2)\), hence for \(DT\) since \(2T\) is a unit. The slope
\(-(1-T)/(2T)\) has integral derivative. Thus \(\Delta_r=0\).

\smallskip
\noindent\emph{Conclusion.}
Substitute the mass estimate and \eqref{eq:dyadic} into
\eqref{eq:spec}. We obtain
\begin{align*}
 \left(\tfrac32g-\tfrac12-\frac{3}{\beta r^2}\right)H
  &\le \tfrac12\log d+\Delta_r+(2g-1)\eta\\
  &\quad+\tfrac12\log(8/3)+\tfrac32(1+g)\log2-0.0609 .
\end{align*}
The term \((2g-1)\eta\) is nonpositive. Here the saving in
\eqref{eq:dyadic} compensates for the subtraction of \(2\eta\)
in the mass. The second line is less than \(1.86\). Since
\(3g/2-1/2>0.04639\), \(3/\beta<4.4\) and \(d<r\), the three
bounds for \(\Delta_r\) give \eqref{eq:quad}.
\end{proof}

\subsection{Exclusion of unit values}

\begin{proposition}\label{prop:unit}
For every prime \(r\ge5\) and every prime \(p\), a nontrivial
primitive solution of \eqref{eq:fermat} has \(z\notin\OO_K^\times\).
\end{proposition}
\begin{proof}
Suppose \(z\) is a unit. Then \(\lambda_C\) vanishes at all finite
places. If \(t\bar t\ne1\), Lemma~\ref{lem:real} gives
\(rh\le H\le2h\), contrary to \(h>0\). Hence \(t\bar t=1\).

For \(r\ge1000\), Lemma~\ref{lem:frob} gives \(H\ge rc_0>46\).
The first line of \eqref{eq:quad} contradicts
\[
           (0.04639r-4.4/r)c_0>\tfrac12\log r+1.86 .
\]
Indeed the difference exceeds \(1.92\) at \(1000\), and its derivative
is \((0.04639+4.4/r^2)c_0-1/(2r)>0\) thereafter.

Suppose now that \(5\le r<1000\). Every factor in \eqref{eq:factor}
is a unit. Put
\[
 a=\frac{x}{x+y},\qquad \delta=2a-1,\qquad
 V=a^r+(1-a)^r=\frac{z^p}{(x+y)^r}.
\]
Then \(a\) is integral and \(V\) is a unit. Since \(\bar t=1/t\)
and \(a=t/(1+t)\), we have \(\bar a=1-a\). Conjugation acts
trivially on \(\OO_K/\rr\), so \(\delta=a-\bar a\in\rr\).
Using \(r\OO_K=\rr^{r-1}\), we obtain
\[
 2^{r-1}V=1+\sum_{j=1}^{(r-1)/2}\binom r{2j}\delta^{2j}
          \equiv1\pmod{\rr^{r+1}} .
\]
All conjugates satisfy this congruence. Since \(K\) is totally
imaginary, \(\N V=1\). Also
\(\rr^{r+1}\cap\Z=r^{\lceil(r+1)/(r-1)\rceil}\Z=r^2\Z\).
Taking norms gives \(2^{(r-1)^2}\equiv1\bmod r^2\). Write
\(2^{r-1}=1+kr\) by Fermat's little theorem. Expansion of
\((1+kr)^{r-1}\) modulo \(r^2\) shows that \(r\mid k\).
Thus \(2^{r-1}\equiv1\bmod r^2\). The following calculation in
Python checks all \(498\) odd integers in the indicated range.
\begin{verbatim}
assert all(pow(2, s-1, s*s) != 1 for s in range(5, 1000, 2))
\end{verbatim}
This excludes the remaining primes, including \(r=5\).
\end{proof}

\subsection{The uniform bound and the cubic change of variables}
Suppose henceforth that \(p\ge1000\). By Propositions~\ref{prop:unit}
and~\ref{prop:linear}, \(z\) is a nonunit and \(r>50\). We first
obtain bounds for \(r\) and \(H\) that hold for both possibilities
for \(t\bar t\).
The inequality \(H\ge rc_0\) now follows from Lemma~\ref{lem:frob}.
We use the quadratic estimate when \(t\bar t=1\) and the following
cubic estimate otherwise.

\begin{lemma}\label{lem:cubic}
Suppose \(p\ge1000\), \(r>50\), \(t\bar t\ne1\) and \(H>46\). Then
\begin{equation}\label{eq:cubic}
       \left(0.36425\left(1-\frac2r\right)-\frac13\right)H
                       <\log r+3 .
\end{equation}
\end{lemma}
\begin{proof}
Let \(\omega\) be a primitive cube root of unity and choose
\(U^3=-A/B\). Over \(E=K(\omega,U)\), of degree at most \(6d\)
over \(\Q\), take
\[
                 W=(1-U,\omega-\omega^2U).
\]
The three terms \(W_1,W_2,W_1+W_2\) are respectively \(1-U\),
\(\omega(1-\omega U)\) and \(-\omega^2(1-\omega^2U)\). All are
nonzero since \(\prod_{j=0}^2(1-\omega^jU)=1-U^3=C/B\).
At infinity the cross terms cancel in the modified norm, giving
\(\norm{W}_{*,v}^2=1+|U|_v^2\). At finite places
\(\norm{W}_v\le\max(1,|U|_v)\). As \(3h(U)=rh\le H\),
\[
             h(W)\le H/3+\log2,\qquad
             h_*(W)\le H/3+\tfrac12\log2 .
\]

For every finite \(v\) set
\[
                 c_v=(\lambda_C(v)-\tfrac32\nu_v(3))_+ .
\]
Where \(C\) is small, \(U\) is a unit and the valuations of
\(1-\omega^jU\) sum to \(\lambda_C(v)\). Away from \(3\) the
pairwise differences are units, so exactly one valuation is positive.
Above \(3\) the pairwise differences have valuation \(\tfrac12\log3\).
Since the sum is at least \(p\log3\), one valuation exceeds
\(\tfrac12\log3\). The other two must then both equal
\(\tfrac12\log3\). Thus the largest valuation is
\(\lambda_C(v)-\log3\), and its excess over the minimum is \(c_v\).
In each case choose the slope in \eqref{eq:slopes} corresponding
to the term of largest valuation.

By Lemma~\ref{lem:real} the contribution to the sum of \(\lambda_C\)
from infinity is at most \(2h\le2H/r\). We obtain
\[
           \mass\ge(1-2/r)H-\tfrac32\log3 .
\]
Condition \eqref{eq:stable} follows, since
\((1/3-2/50)46>\tfrac32\log3+4\log2+3/2\).

At \(r\) the extension is tame. At \(3\) the absolute ramification
index divides six, since \(K\) is unramified there and the two
successive adjunctions have local ramification indices dividing two
and three, respectively. Thus \eqref{eq:eps} and \eqref{eq:loss}
give a total loss at these places of at most
\(\tfrac12\log r+\log3\).

Let \(v\mid\ell\) with \(\ell\nmid3r\). The field \(K(\omega)\)
is unramified at \(\ell\), and adjoining \(U\) gives a cyclic
extension of degree dividing three. In particular the extension
is tame even at \(2\). If \(c_v>0\), then \(c_v\ge p\log\ell\)
by \eqref{eq:multiples}, giving \(L_v\le c_v/(\beta p^2)\).

Suppose \(c_v=0\). If \(U\) is a unit, it is a cube root of a unit
in residue characteristic different from three, so the extension is
unramified. Otherwise one of \(U,1/U\), say \(V\), satisfies
\(\nu_v(V)\ge(r/3)\log\ell\), by \eqref{eq:multiples}.
Hence \(DV\) is integral by \eqref{eq:jet}. If \(V=1/U\), multiply
\(W\) by \(1/U\) to obtain \((V-1,\omega V-\omega^2)\).
In either form the two coordinates are units with integral derivatives,
since \(D\omega\) is integral. We may take \(\eps_v=0\).

Finally, \(g_p=g-1/(\beta p^2)>0.36425\). On absorbing the terms
\(c_v/(\beta p^2)\) in the left side of \eqref{eq:spec} we obtain
\begin{align*}
 \big(0.36425(1-2/r)-1/3\big)H
 &<\tfrac12\log(12rd)-0.0609+(1+\tfrac32g)\log3\\
 &<\log r+3 ,
\end{align*}
using \(d<r\) and \(g_p<g\). This proves \eqref{eq:cubic}.
\end{proof}

\subsection{Bounding the conductor and the height}

\begin{proposition}\label{prop:range}
Under the assumption \(p\ge1000\), we have
\begin{equation}\label{eq:bound}
                r<1500,\qquad H<64(\log r+3).
\end{equation}
Moreover, \(z\OO_K=\rr^m\) for some \(m\ge1\).
\end{proposition}
\begin{proof}
If \(H\le46\), both bounds follow from \(H\ge rc_0\)
by Lemma~\ref{lem:frob}. Suppose \(H>46\).

For \(t\bar t=1\), the weakest of the bounds in \eqref{eq:quad} gives
\[
         (0.04639-4.4/r^2)H<\log r+1.86 .
\]
The coefficient exceeds \(1/64\) for \(r\ge50\). If \(r\ge1500\),
the lower bound \(H\ge rc_0\) contradicts this inequality. In fact
\[
   (0.04639r-4.4/r)c_0-\log r-1.86
\]
exceeds \(1.68\) at \(1500\) and has derivative greater than
\(0.04639c_0-1/1500>0\) thereafter.

If \(t\bar t\ne1\), the coefficient in \eqref{eq:cubic} is at least
\(0.36425(1-2/50)-1/3>1/64\). By Lemma~\ref{lem:real},
\(H\ge r\log2/3\). Substituting this lower bound into
\eqref{eq:cubic} would give
\[
         \big((0.36425-1/3)r-2\cdot0.36425\big)
                    \frac{\log2}{3}-\log r-3<0 .
\]
The left side exceeds \(0.23\) at \(1500\) and has positive
derivative for \(r\ge1500\), since
\((0.36425-1/3)(\log2)/3>1/1500\). This proves \eqref{eq:bound}.

If some \(\LL\ne\rr\) divides \(z\), apply \eqref{eq:ordinary},
\(h\le H/r\) and \eqref{eq:bound} to get
\begin{align*}
 p &\le\frac{d}{\log r}\left(\frac Hr+\log2\right)
    <64\left(1+\frac3{\log r}\right)+\frac{r\log2}{\log r}\\
   &<64\left(1+\frac3{\log50}\right)
                  +\frac{1500\log2}{\log1500}<255.25 .
\end{align*}
Here \(r/\log r\) increases for \(r\ge50\). This contradicts
\(p\ge1000\). Since \(z\) is a nonunit, the asserted ideal
factorization follows.
\end{proof}

\subsection{The unique prime above the conductor}

\begin{lemma}\label{lem:last}
If \(p\ge1000\), then \(t\bar t=1\) and \(H\ge c_0\max(r,p)\).
\end{lemma}
\begin{proof}
Let \(m=\ord_\rr z\ge1\), as in Proposition~\ref{prop:range}.
By \eqref{eq:n} the exceptional order is \(n=pm-r+1\ge2\).
If \(n=2\), then \(pm=r+1<2000\) is even. Since \(p\) is odd,
\(m\) would be even and \(pm\ge2000\). Thus \(n\ge3\).

Multiplying \(y\) by a suitable \(r\)-th root of unity, we may
assume \(\ord_\rr(x+y)=n\). This change preserves \(t\bar t\),
\(h\) and \(H\). For \(j=1,2\), put
\[
        V_j=\frac{x+\zeta^j y}{\zeta^j-1}
            =y+\frac{x+y}{\zeta^j-1}.
\]
Each numerator has order one at \(\rr\) and no other prime
divisor, by \eqref{eq:factor} and Proposition~\ref{prop:range}.
The denominator also generates \(\rr\), so \(V_j\) is a global
unit. Both units are congruent to \(y\) modulo \(\rr^2\).
Hence \(u=V_1/V_2\equiv1\bmod\rr^2\).

The unit \(u/\bar u\) has modulus one at every embedding. By
Kronecker's theorem it lies in \(\mu_{2r}\). It is also congruent
to one modulo \(\rr^2\), since conjugation fixes \(\rr\).
The elements \(-\zeta^i\) reduce to \(-1\) modulo \(\rr\), and
\(\ord_\rr(1-\zeta^i)=1\) for \(i\not\equiv0\bmod r\). Thus
\(u/\bar u=1\), so \(u\) is real.

Under the chosen complex embedding the numbers
\[
              \frac{V_j}{x+y}=\frac{y}{x+y}+\frac{1}{\zeta^j-1},
                       \qquad j=1,2,
\]
have the same real part, since \(\operatorname{Re}(1/(\zeta^j-1))=-1/2\).
They are distinct and their ratio is real. If their common real part
were nonzero, that ratio would be one. Hence
\(\operatorname{Re}(y/(x+y))=1/2\), which gives
\(\lvert x/(x+y)\rvert=\lvert y/(x+y)\rvert\). Consequently
\(t\bar t=1\).

Finally \(s=-t\) satisfies \(s-1=-(x+y)/y\in\rr^n\OO_{K,\rr}\).
Since \((25/156)\log r>c_0\), Lemma~\ref{lem:frob} yields
\[
      H\ge rh\ge rc_0+\frac{25}{156}\frac{rn\log r}{r-1}
               \ge c_0(r+n)=c_0(pm+1).
\]
As \(m\ge1\) and \(n\ge3\), this proves the assertion.
\end{proof}

\subsection{Completion of the proof}

\begin{proof}[Proof of Theorem~\ref{thm:rrp}]
The unit assertion is Proposition~\ref{prop:unit}. Thus any
nontrivial primitive solution satisfies \(p<20r\) by
Proposition~\ref{prop:linear}. Suppose
\(p\ge1000\) and put \(M=\max(r,p)\). Lemma~\ref{lem:last} gives
\(t\bar t=1\) and \(H\ge c_0M>46\). Since \(\rr\mid z\), the
second line of \eqref{eq:quad} implies \(f_M(r)<0\), where
\[
 f_M(s)=\left(0.04639-\frac{4.4}{s^2}\right)c_0M
                              -\frac34\log s-1.86 .
\]
For fixed \(M\) we have
\[
              f_M'(s)=\frac{8.8c_0M-\tfrac34s^2}{s^3}.
\]
The derivative can change sign only from positive to negative.
Hence the minimum on \([50,M]\) occurs at an endpoint. At
\(M=1000\) we have
\[
        f_{1000}(50)>2.1675,\qquad f_{1000}(1000)>0.1945.
\]
The first endpoint \(f_M(50)\) increases linearly with \(M\), and
\[
 \frac{d}{dM}f_M(M)=\left(0.04639+\frac{4.4}{M^2}\right)c_0
                           -\frac{3}{4M}>0\qquad(M\ge1000).
\]
It follows that \(f_M(r)>0\) for \(50<r\le M\), a contradiction.
We have shown \(p<1000\) as well as \(p<20r\), proving the theorem.
\end{proof}

\section{The equation of signature \texorpdfstring{\((p,p,r)\)}{(p,p,r)}}\label{sec:ppr}

\subsection{Solutions with torsion quotient}\label{sec:torsion}
Consider \eqref{eq:main} for primes \(p,r\) satisfying \eqref{eq:range}.
For \(r=2\) the field is \(\Q\). Part~2 of the Main Theorem of
Darmon and Merel~\cite{DM} applies for \(p\ge4\). The cases
\(xyz=\pm1\) excluded by their convention are impossible, since the
sum of two signs cannot be one. This proves both assertions at \(r=2\).
For odd \(r\) we first determine the exceptional family. The
following proposition needs only the oddness of the two primes.

\begin{proposition}\label{prop:torsion}
For odd primes \(p,r\), all nontrivial primitive solutions with
\(t=x/y\in\mu(K)\) are given by \eqref{eq:family} if \(p\ne r\).
There are none if \(p=r\).
\end{proposition}
\begin{proof}
Since \(x/y\) is a unit, \(x,y\) are units by coprimality. We have
\(z^r=y^p(1+t^p)\). If \(t^p=-1\), then \(z=0\). If \(t^p=1\),
the right side has order one above \(2\). If \(t^p=-\zeta^k\)
with \(r\nmid k\), it has order one at \(\rr\). Neither order is
divisible by \(r\). The only remaining case is \(t^p=\zeta^k\ne1\),
which requires \(p\ne r\) and \(t=\zeta^j\) with \(1\le j<r\).
Now \(\N(1+\zeta^{jp})=\Phi_r(-1)=1\). Thus \(z\) is a unit.
For \(rb-pa=1\), set \(w=y^b z^{-a}\). Using \(z^r=y^p U_j\)
gives \(w^r=yU_j^{-a}\) and \(w^p=zU_j^{-b}\). This proves
\eqref{eq:family}, and direct substitution proves the converse.
\end{proof}

\subsection{Choice of the fourth root}
For the rest of this section suppose \eqref{eq:range} holds and let
\((x,y,z)\) be a nontrivial primitive solution of \eqref{eq:main}
with \(r\) odd and \(t=x/y\notin\mu(K)\). Now \(A=x^p\), \(B=y^p\),
\(C=z^r\) and \(p\ge338\). In particular, by Lemma~\ref{lem:frob},
\[
                         H\ge ph>0.15598p>52 .
\]
For \(r=3\) interchange \(x,y\) if
necessary so that \(|A|\ge|B|\) at the unique infinite place.
Choose a term \(T\), its exponent \(m\), and a fourth root \(U\)
according to the following table.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Condition&\(T\)&\(m\)&\(U^4\)&\(1-U^4\)\\
\midrule
\(r\ge5,\ t\bar t\ne1\)&\(C\)&\(r\)&\(-A/B\)&\(C/B\)\\
\(r\ge5,\ t\bar t=1\)&\(A\)&\(p\)&\(B/C\)&\(A/C\)\\
\(r=3\)&\(A\)&\(p\)&\(B/C\)&\(A/C\)\\
\bottomrule
\end{tabular}
\end{center}
In every case \(4h(U)\le H\), \(U^4\ne0,1\), and \(m\ge5\).
Put \(\lambda(v)=\lambda_T(v)\), \(\Lambda=\Lambda_T\), and define
\[
 c_v=(\lambda(v)-3\nu_v(2))_+,\quad
 \eta=\sum_{\substack{v\mid2\\\lambda(v)>0}}n_v\log2,\qquad
 \mass=\sum_{v\nmid\infty} n_v c_v=H-\Lambda-3\eta .
\]
Indeed \(\lambda(v)\ge m\log2\) wherever \(T\) is small above \(2\).
Lemma~\ref{lem:real} gives \(\Lambda\le2h\le2H/p\) in the first case
and \(\Lambda\le\log2\) in the second. For \(r=3\) we have
\(\Lambda\le\log2\) since \(|B|\le|A|\) and \(|C|\le2|A|\).
With \(E=K(\ii,U)\), we use the rows
\(W(V)=(1+V,\ii(1-V))\) of Lemma~\ref{lem:four} over \(E\).

\subsection{The four slopes}
For each \(V=U,\ii U\), at a finite place where \(T\) is small,
\(V\) is a unit and \(\nu_v(1-V^4)=\lambda(v)\).
Let \(\xi\) be the nearest fourth root of unity to \(V\) at this
place. We give the two rows used for the slope and the corresponding
numerator below.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
\(\xi\)&\(1\)&\(-1\)&\(\ii\)&\(-\ii\)\\
\midrule
\(\alpha_v\)&\((1,0)\)&\((0,1)\)&\((1,1)\)&\((1,-1)\)\\
\(\delta_v\)&\((0,1)\)&\((-1,0)\)&\((0,1)\)&\((0,1)\)\\
\(\det(\alpha_v,W(V))\)&\(-\ii(V-1)\)&\(-(V+1)\)&
\(-(1+\ii)(V-\ii)\)&\((1-\ii)(V+\ii)\)\\
\bottomrule
\end{tabular}
\end{center}
All four bases have determinant one. At odd residue characteristic
the roots have distinct reductions. Exactly one difference \(V-\xi\)
has positive valuation, equal to \(\lambda(v)\). The denominator is a
unit, so \(\nu_v(s_v)=c_v\).

At \(v\mid2\) write \(l=\log2\). One difference must have valuation
greater than \(l\), since their valuations sum to at least \(5l\).
The differences from the other roots then have valuations
\(l,l/2,l/2\), by the distances between the fourth roots of unity.
Thus the nearest root is unique and
\(\nu_v(V-\xi)=\lambda(v)-2l\). For \(\xi=\pm1\) the denominator
has valuation \(l\), giving slope valuation \(\lambda(v)-3l\).
For \(\xi=\pm\ii\) the denominator and the coefficient \(1\pm\ii\)
both have valuation \(l/2\), giving slope valuation
\(\lambda(v)-2l\). In particular \(\nu_v(s_v)\ge c_v\) in all cases.
At a place where \(T\) is a unit take a signed ratio of the two
coordinates with maximal denominator and put \(w_v=c_v=0\).

\subsection{Stability and the two heights}
For either choice of \(V\), the mass \(\sum n_vc_v\) assigned to a
single direction is at most
\[
            h(V-\xi)\le h(V)+\log2\le H/4+\log2 .
\]
Indeed \(c_v\le\nu_v(V-\xi)\) on that direction and the sum of
positive finite valuations is bounded by \(h((V-\xi)^{-1})\).
The four rows give distinct lines. Since \(H\ge ph>52\), the bounds
on \(\Lambda\) give \(\mass\ge0.98H-3\log2\).
With \(w_v=\beta_v c_v\), twice the left side of \eqref{eq:stability} is
therefore at least
\[
 b_{\rm d}(0.98H-3\log2)-2b_{\rm a}(H/4+\log2)>1 .
\]
This holds also on the Galois closure, as the mass on each line is
unchanged. Thus we may apply Lemma~\ref{lem:four} separately to
the two rows once we have checked the jet bounds.

At infinity the squared Euclidean norm is \(2(1+|V|_v^2)\).
At finite places the maximum norm is at most \(\max(1,|V|_v)\).
If \(T\) is small over \(2\), the minimum coordinate valuation is
\(l\) for \(\xi=\pm1\) and \(l/2\) for \(\xi=\pm\ii\).
Multiplication by \(\ii\) interchanges these two cases, giving
\begin{equation}\label{eq:height}
       \tfrac12\big(h_2(W(U))+h_2(W(\ii U))\big)
            \le H/4+\log2-\tfrac34\eta .
\end{equation}

\subsection{Verification of the jet conditions}
For a finite place above \(\ell\), put \(l=\log\ell\).
We apply \eqref{eq:jet} in any field containing the slope, together
with the logarithmic product rule \eqref{eq:logjet}.

\smallskip
\noindent\emph{Odd primes.}
The extension from \(K\) to \(E\) has ramification indices dividing
eight, since one adjoins \(\ii\) and then a fourth root over a field
containing \(\mu_4\). Since the ramification of \(K/\Q\) at \(r\) is tame,
all odd places of \(E\) are tame.
Above \(r\) we may always take \(\eps_v=\log r\). Denote by
\(\Delta_r\) the average of the two weighted sums of \(L_v\)
above \(r\), so that \(\Delta_r\le\tfrac12\log r\).
If \(\ell\ne r\) and \(c_v>0\), take \(\eps_v=l\). Then
\(c_v\ge ml\) by \eqref{eq:multiples}, so \eqref{eq:sharp} applies.

Suppose \(\ell\ne r\) is odd and \(c_v=0\). If \(V\) is a unit,
\(E\) is unramified locally, since we have adjoined roots of units
of orders prime to \(\ell\). An integral slope has integral derivative.
Otherwise let \(P=V\) or \(V^{-1}\) have positive valuation \(s\).
After dividing the row by \(V\) in the second case the slope can be
taken to be
\begin{equation}\label{eq:ratio}
                   \pm\ii\,\frac{1-P}{1+P}.
\end{equation}
Here \(D\ii\) is integral and \(\nu_v(DP)\ge s-l\) by
\eqref{eq:jet}. Except when \(r=3\) and \(C\) is small,
\(s\ge5l/4\), and \(\eps_v=0\) suffices. In the exceptional case
\(s=\lambda_C(v)/4\ge3l/4\), so \(\eps_v=l/4\) suffices. The
extra loss is at most \(l/8\le\lambda_C(v)/24\).

\smallskip
\noindent\emph{Places above \(2\) with \(T\) small.}
Here \(l=\log2\). In the completion of \(K\) below \(v\), the
polynomial \(X^4-U^4\) at \(1\) has value of valuation
\(\lambda(v)\ge5l\), greater than twice the valuation of its
derivative. Hensel's lemma gives a fourth root in that completion.
All four roots therefore belong to its extension by \(\ii\).
This extension has \(e=2\) and \(b=2\), since \(K\) is unramified
at \(2\) and \(1-\ii\) has Eisenstein polynomial \(X^2-2X+2\)
with derivative of valuation \(l\) there \cite[Chapter~III]{Serre}.
Taking \(\eps_v=3l/2\) in \eqref{eq:jet} gives
\(L_v\le3l/4\). When \(m=p\) we have \(c_v\ge(p-3)l\), and
\eqref{eq:loss} improves this to
\[
               L_v\le \frac{9l}{4b_{\rm d}(p-3)}<0.02l .
\]

\smallskip
\noindent\emph{Places above \(2\) with \(T\) a unit.}
Take \(P=V\) or \(V^{-1}\) integral and use \eqref{eq:ratio}.
If \(P\) is a unit, then \(P^4\) does not reduce to one, since
\(T\) is a unit and \(V^4\) is a unit. Hence \(1+P\) is a unit in
all cases. Write \(s=\nu_v(P)\). The fourth power belongs to \(K\),
unramified above \(2\). By \eqref{eq:jet} applied to \(P^4\)
and the logarithmic product rule,
\[
 \nu_v(DP)\ge
 \begin{cases}
 -2l& (s=0),\\
 s-3l& (s>0).
 \end{cases}
\]
Indeed \(4DP/P\equiv D(P^4)/P^4\) modulo the valuation ring.
Also \(\nu_v(D\ii)\ge-l\) by \(\ii^2=-1\). The inverse rule gives
\[
  D\left(\frac{1-P}{1+P}\right)
       \equiv -\frac{2DP}{(1+P)^2}\pmod{\OO_{\mathbb C_2}} .
\]
Thus \(\eps_v=l\) works if \(s=0\) or \(s\ge l\).
The only other possibility is \(r=3\) with \(C\) small and
\(s\ge3l/4\). Then \(\eps_v=5l/4\) works. The loss is at most
\(l/2\) plus an additional \(l/8\le\lambda_C(v)/24\) in this last case.

\subsection{Averaging}
Put \(\delta_3=1\) if \(r=3\) and \(0\) otherwise. The additional
losses just found sum to at most \(\delta_3 H/24\). For every
positive \(c_v\), changing \(U\) to \(\ii U\) interchanges the two
pairs of directions. At places away from \(2r\) we apply
\eqref{eq:sharp} before averaging. At \(2r\) we use \(a_m c_v\)
as a lower bound for the average before deducting the local loss.
By Lemma~\ref{lem:four} and \eqref{eq:height} we obtain
\begin{align*}
 a_m(H-\Lambda-3\eta)
 &\le H/4+\log2-\tfrac34\eta+\tfrac12\log(4d)+\kappa+\Delta_r\\
 &\quad+\tfrac12(\log2-\eta)+\theta_m\eta+\delta_3 H/24,
\end{align*}
where we take \(\theta_m=0.02\) if \(m=p\) and \(0.75\) otherwise.
Since \(0\le\eta\le\log2\), the coefficient \(3a_m-5/4+\theta_m\)
of \(\eta\) after rearranging is negative for \(m=p\). Otherwise
it is \(3a_m-1/2>0\). Consequently
\begin{equation}\label{eq:master}
 \boxed{\displaystyle
 (a_m-\tfrac14-\tfrac{\delta_3}{24})H
 \le a_m\Lambda+\tfrac12\log(4d)+\kappa+\Delta_r+(1+B_m)\log2,}
\end{equation}
where \(B_m=1/2\) for \(m=p\) and \(B_m=3a_m\) otherwise.
When \(p=r\), we may also replace \(1/2\) by the larger \(3a_m\).

\subsection{Equal moduli for \texorpdfstring{\(r\ge5\)}{r at least five}}
Assume \(r\ge5\) and \(t\bar t=1\). In \eqref{eq:master} take
\(m=p\), \(\Lambda=\Lambda_A\le\log2\) and
\(\Delta_r\le\tfrac12\log r\). By \eqref{eq:nums} and \(d<r\),
\[
 0.0517H<\log r+2.802\log2-0.335<\log r+1.608 .
\]
On the other hand, Lemma~\ref{lem:frob} gives
\[
 0.0517H\ge0.0517ph>
 0.00806(200+125\log r)>\log r+1.608 .
\]
This is a contradiction.

\subsection{Unequal moduli for \texorpdfstring{\(r\ge5\)}{r at least five}}
Now \(m=r\). Lemma~\ref{lem:real} gives \(\Lambda_C\le2h\) and
\(h\ge(\log2)/3\). By \eqref{eq:master},
using the weaker bound \(B_m\le3a_r\) also if \(p=r\), we have
\begin{equation}\label{eq:unequal}
 \big((a_r-\tfrac14)p-2a_r\big)h
 <\tfrac12\log(4r(r-1))+(1+3a_r)\log2-0.335 .
\end{equation}
For \(r\ge7\) the right side is less than
\(\log r+2.906\log2-0.335<\log r+1.680\). The left side is greater
than
\[
 \big(0.038(200+125\log r)-0.604\big)\frac{\log2}{3}
                       >1.61+1.09\log r .
\]
Since \(0.09\log7>0.07\), this is impossible.

\subsection{The field of fifth roots of unity}\label{sec:five}
Suppose \(r=5\) and \(t\bar t\ne1\). Substitution into
\eqref{eq:unequal} gives
\begin{equation}\label{eq:five}
                  (0.0251p-0.552)h<3.124 .
\end{equation}
We have \(p\ge402\) by \eqref{eq:range}. Thus \(h<0.328\).
By coprimality the finite places contribute zero to \(h(x:y)\),
so \(\log\N x,\log\N y\le4h<\log5\). Both \(2\) and \(3\) have
order four modulo \(5\), so they are inert in \(K=\Q(\zeta_5)\).
The prime ideals above them have norms \(2^4\) and \(3^4\),
respectively. Thus every nonzero prime ideal has norm at least
\(5\), and \(x,y\) are units.

Let \(a=t\bar t\), a totally positive unit in \(\Q(\sqrt5)\)
different from one. Its conjugates are \(q,q^{-1}\), say \(q>1\).
The moduli of the four conjugates of \(t\) are \(\sqrt q,\sqrt q,1/\sqrt q,1/\sqrt q\).
Thus \(\log q=4h<1.312<\log(2+\sqrt3)\), and
\[
             2<\operatorname{Tr}_{\Q(\sqrt5)/\Q}(a)=q+q^{-1}<4 .
\]
Since the trace is an integer, it is three. Hence \(a^2-3a+1=0\).
Putting \(\phi=(1+\sqrt5)/2\), we obtain \(q=\phi^2\), so that
\(|t|_v=\phi^{\pm1}\) at infinity and \(h=\tfrac12\log\phi>0.24\).

We first show that \(C\) is a unit at all places above \(2\) and \(5\).
Each of these primes has a unique prime ideal above it in \(K\), since
\(2\) has order four modulo \(5\) and \(5\) is totally ramified.
Thus complex conjugation fixes both prime ideals. If either divided
\(C=y^p(1+t^p)\), we would have \(t^p\equiv\bar t^p\equiv-1\)
modulo that ideal, whence \(a^p\equiv1\). But \(X^2-3X+1\) reduces
to \(X^2+X+1\) at \(2\) and to \((X+1)^2\) at \(5\). The reduction
of \(a\) therefore has order three at \(2\) and order two at \(5\).
Neither order divides the prime \(p>5\).

We now sharpen the estimates preceding \eqref{eq:master} for
\(T=C\) and \(U^4=-t^p\). We have \(\eta=0\) and \(c_v=0\) for
\(v\mid10\). At \(5\) the extension \(E/K\) is unramified, since
\(X^4-U^4\) has separable reduction and \(E\) is its splitting field
over \(K\). Thus the absolute ramification index is four and the
different exponent is three. For the integral slopes at these places
the first bound in \eqref{eq:jet} allows us to take
\(\eps_v=\tfrac34\log5\), leaving the weights unchanged. By
\eqref{eq:loss}, \(\Delta_5\le\tfrac38\log5\). The loss above \(2\)
is at most \(\tfrac12\log2\).

Put \(u=\phi^{-p/2}\). For \(V=U,\ii U\) we have \(h(V)=ph/4\)
and \(|V|_v=\phi^{\pm p/4}\) at infinity. Hence
\(\norm{W(V)}_{2,v}^2=2\max(1,|V|_v)^2(1+u)\) there. The finite
maximum norm is at most \(\max(1,|V|_v)\), so
\[
             h_2(W(V))\le ph/4+\tfrac12\log2+\tfrac12\log(1+u).
\]
At every infinite place the smaller of \(|A|_v,|B|_v\) is \(u^2\)
times the larger. The reverse triangle inequality gives
\(\Lambda_C\le-\log(1-u^2)\), whence
\(\mass=H-\Lambda_C\ge ph+\log(1-u^2)\).

\begin{samepage}
Every place with \(c_v>0\) lies away from \(2\) and \(5\), so
\eqref{eq:sharp} applies there. Averaging \eqref{eq:four} for the two
choices of \(V\) and using \(d=4\), we obtain
\[
 a_5\mass\le
 \tfrac12\big(h_2(W(U))+h_2(W(\ii U))\big)
 +\tfrac12\log16+\kappa+\tfrac38\log5+\tfrac12\log2 .
\]
Substituting the preceding bounds for \(\mass\) and \(h_2(W(V))\) gives
\[
 (a_5-\tfrac14)ph
 \le \tfrac12\log16+\kappa+\tfrac38\log5+\log2
       +\tfrac12\log(1+u)-a_5\log(1-u^2).
\]
Since \(0<u<(2/3)^{201}<10^{-3}\), we have
\[
 \tfrac12\log(1+u)-a_5\log(1-u^2)
 \le \frac{u}{2}+\frac{0.276u^2}{1-u^2}<0.000501 .
\]
It follows that \((a_5-\tfrac14)ph<2.35\). On the other hand,
\eqref{eq:nums} gives \((a_5-\tfrac14)ph>0.0251\cdot402\cdot0.24>2.42\).
This contradiction completes the case \(r=5\).
\end{samepage}

\subsection{The field of third roots of unity}
Let \(r=3\), with \(|x|\ge|y|\) at the unique infinite place.
We have
\[
       h=\log|x|=\tfrac12\log\N x,\qquad
       \Lambda_A\le\log2 .
\]
In this case \(m=p\). Put \(D_3=0.0517-1/24>0\). Applying
\eqref{eq:master} with \(d=2\) yields
\begin{equation}\label{eq:three}
 D_3 H < 0.302\Lambda_A+\tfrac12\log8-0.335+
                      \Delta_3+\tfrac32\log2 <2.504 ,
\end{equation}
where we used \(\Delta_3\le\tfrac12\log3\).
Since \(D_3\cdot337\cdot(\log5)/2>2.72\), we must have
\(\N x\le4\). The norm cannot be one as \(h>0\), and cannot be two
as \(2\) is inert in \(\Q(\zeta_3)\). Thus \(\N x=3\) or \(4\).
Each of these norms corresponds to a unique prime ideal, so
coprimality implies \(\N y<\N x\). Consequently
\[
 \Lambda_A\le\log(1+|B/A|)\le (3/4)^{p/2}<0.01.
\]
This improves the upper bound in \eqref{eq:three} to \(2.30\),
whereas \(D_3\cdot337\log2>2.34\). This excludes \(\N x=4\).

If \(\N x=3\), then \(x\OO_K=\rr\), and at each place above \(3\)
we have \(c_v=(p/2)\log3\) and \(\eps_v=\log3\).
By \eqref{eq:loss},
\[
     L_v\le\frac{2\log3}{b_{\rm d}p}<0.02\log3 .
\]
Hence \(\Delta_3\le0.02\log3\). With \(\Lambda_A<0.01\), the
right side of the first inequality in \eqref{eq:three} is less than
\(1.78\). This contradicts \(D_3H\ge D_3\cdot337\cdot(\log3)/2>1.85\).

\begin{proof}[Proof of Theorem~\ref{thm:ppr} and Corollary~\ref{cor:all}]
The case \(r=2\) was settled in Section~\ref{sec:torsion}. For odd
\(r\), the preceding arguments exclude every nontrivial primitive
solution with \(x/y\notin\mu(K)\) in the range \eqref{eq:range}.
Proposition~\ref{prop:torsion} gives the asserted classification.
\end{proof}

\section*{Acknowledgements}
The authors would like to thank Artane Jérémie Siad for fruitful
discussions on generalized Fermat equations and related questions,
particularly those concerning effective solutions to the generalized Fermat equations of
signature \((p,q,r)\).

\end{document}